\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A dyadic series for the capacity of the binary deletion channel},
  pdfauthor={Yutong Zhang and Yaoran Yang},
  pdfsubject={Binary deletion channel capacity and the high-deletion limit}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Cdel}{C_{\mathrm{del}}}
\newcommand{\bin}{\operatorname{Bin}}

\newcommand{\bits}{\{0,1\}}

\newcommand{\ind}{\mathbf{1}}

\newcommand{\eps}{\varepsilon}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\allowdisplaybreaks[1]
\begin{document}

\title[Capacity of the binary deletion channel]{A dyadic series for the
capacity of the binary deletion channel}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 14, 2026}
\begin{abstract}
For the binary deletion channel with survival probability $p$, we
express the average-error capacity $C(p)$ as $p$ minus a uniformly
convergent series of polynomials in $p$ and $1-p$. The positive dyadic
coefficients are computed from subsequence multiplicities by a finite
integer recurrence. Truncation at
degree $N=2^J$, $J\ge2$, gives an upper bound with error at most
$2\sqrt{p/N}+\log_2(N+1)/N+(4N+1)/N^4$. The achievability proof uses
a single block input distribution and a decoder that observes only
the concatenated trace. A bound on the mutual information lost to
duplications after deletion yields $C(p)=\kappa p+O(p^2)$ as
$p\downarrow0$, where $\kappa$ is the limiting capacity per surviving
bit. The same integer recurrence gives an absolutely convergent
series for $\kappa$.
\end{abstract}
\maketitle

\section{The capacity formula}\label{sec:intro}
Let $d$ be the deletion probability and $p=1-d$ the survival
probability. The binary deletion channel uses a retention mask
independent of the input, with independent $\operatorname{Bernoulli}(p)$
entries. The surviving bits, in order, form the output word, or
\emph{trace}.
Neither the encoder nor the decoder observes the retention mask.
Write $C(p)=\Cdel(1-p)$ for the supremum of achievable rates in bits
per input bit. A rate $R$ is achievable if there are length-$n$ codes
with $M(n)$ equiprobable messages, $\liminf_{n\to\infty}n^{-1}\log M(n)
\ge R$, and average error probability tending to zero.
Throughout, $\log=\log_2$, $\ln$ denotes the natural logarithm,
$H$ denotes entropy in bits, and $h_2$ denotes binary entropy.

Revealing the mask to the decoder gives a binary erasure channel
of capacity $p$. The expansion of the loss $p-C(p)$ begins with
\[
             \frac34 p^2(1-p)^2+\frac{43}{64}p^3(1-p).
\]
The two summands correspond to output lengths two and three,
respectively, for a block of four input bits.

\begin{theorem}\label{thm:main}
For every $0\le p\le1$,
\begin{equation}\label{eq:main}
 C(p)=p-\sum_{j=2}^{\infty}\frac{1}{2^{4j}}
             \sum_{k=2}^{2^j-1} a_{2^j,k}\,p^k(1-p)^{2^j-k}.
\end{equation}
For $n=2^j$, $j\ge2$, and $2\le k<n$, the coefficients $a_{n,k}$
defined in Section~\ref{sec:rule} are strictly positive integers.
Set $U_2(p)=p$. For $N=2^J$ with $J\ge2$, let $U_N(p)$ denote the
right-hand side of~\eqref{eq:main} truncated at $j=J$. Then
\begin{equation}\label{eq:tail}
 0\le U_N(p)-C(p)
 \le 2\sqrt{\frac pN}+\frac{H(\bin(N,p))}{N}+\frac{4N+1}{N^4}.
\end{equation}
In particular, the series converges absolutely and uniformly on $[0,1]$.
\end{theorem}

Using $p\le1$ and $H(\bin(N,p))\le\log(N+1)$ in~\eqref{eq:tail}
gives a truncation bound uniform in $p$. At $p=1/2$,
\[
 \Cdel(1/2)=\tfrac12-\sum_{j\ge2}2^{-2^j-4j}
                 \sum_{k=2}^{2^j-1} a_{2^j,k}.
\]

\paragraph{Relation to earlier work.}
Dobrushin's coding theorem~\cite{Dob} expresses capacity as a limit
of normalized finite-block mutual information maxima.
Fertonani and Duman~\cite{FD} obtained an upper bound by revealing the
number of surviving bits in each block and a lower bound by subtracting
the entropy of the block output lengths. Dalai~\cite{Dalai} proved that
the capacity per input bit of a channel retaining exactly $k_n$ of
$n$ bits at uniformly chosen positions converges to $C(p)$ whenever
$k_n/n\to p$.
These finite-block bounds allow $C(p)$ to be computed to arbitrary
precision given sufficiently accurate approximations to $p$.
Cheraghchi and Ribeiro~\cite{CR} discuss the problem of finding an
explicit expression for capacity. For numerical evaluation, the midpoint
of the bounds of Papailiopoulos~\cite{Pap} has a uniform error below
$0.0095$ bits per input bit.

The coefficients in~\eqref{eq:main} are computed by an integer
variant of the Blahut--Arimoto algorithm~\cite{Arimoto,Blahut}.
The iteration count is fixed by the block length. The only channel
data needed are the subsequence multiplicities for the $2^n$ input
words.

\paragraph{Proof strategy.}
Conditioning on the output length gives a family of fixed-count
channels. If the encoder knows the count in advance, it can optimize
the input distribution for each channel separately. The recurrence
bounds each maximum from above and produces a corresponding input
distribution. In the random coding argument, the input distribution
for each block is selected using an independent sample from the
output-length distribution.
The gaps in a uniform random subset control the resulting loss in
mutual information. Comparing a block with its two halves at a fixed
total count yields the positivity of each coefficient.
Section~\ref{sec:edge} analyzes $C(p)/p$ as $p\downarrow0$.

\section{The integer coefficients}\label{sec:rule}
For the recurrence take $n=2^j$ with $j\ge1$. Set $D_{n,k}=0$ for
$k=0,1,n$, so the entire row at $n=2$ is zero. For $2\le k<n$ set
$b=\binom nk$. For $x\in\bits^n$ and $y\in\bits^k$, define
\[
 m_{xy}=\#\{1\le i_1<\cdots<i_k\le n:
                 x_{i_1}\cdots x_{i_k}=y\}.
\]
Each row sums to $b$. The multiplicities are defined for any input
length. For example, $m_{001,01}=2$ because either zero
can be retained along with the one.

Start with $w_0(x)=1$ for every $x$. Put
\[
 S_t=\sum_x w_t(x),\qquad B_t(y)=\sum_x w_t(x)m_{xy}.
\]
For $t=0,\ldots,n^3-1$ update all weights simultaneously by the rule
\begin{equation}\label{eq:update}
 w_{t+1}(x)=
 \ceil{ \left(
 \frac{(w_t(x)S_t)^b\prod_{y:m_{xy}>0}m_{xy}^{\,m_{xy}}}
      {\prod_{y:m_{xy}>0}B_t(y)^{\,m_{xy}}}
 \right)^{1/b}}.
\end{equation}
Every column is nonzero and the weights stay positive. For positive integers
$A,B$, the ceiling of $(A/B)^{1/b}$ is the integer $v$ satisfying
$(v-1)^bB<A\le v^bB$. Equivalently it is one plus the integer $b$th root
rounded down of $\floor{(A-1)/B}$. Thus~\eqref{eq:update} needs no real
arithmetic. Define
\begin{equation}\label{eq:D}
 h_{n,k}=\floor{\log S_{n^3}},\qquad D_{n,k}=n^3 k-h_{n,k}-2n .
\end{equation}
The integer $h_{n,k}$ is the bit length of $S_{n^3}$ minus one.
The offset $2n$ ensures a strict comparison between successive block
lengths in Lemma~\ref{lem:positive}.

For $n=2m\ge4$, the coefficient in~\eqref{eq:main} is
\begin{equation}\label{eq:a}
 a_{n,k}=\binom nk D_{n,k}
      -16\sum_{i=0}^{m}\binom mi\binom m{k-i}D_{m,i},
\end{equation}
where binomial coefficients outside their natural range are zero.
Thus $a_{n,k}$ depends only on the rows of $D$ at lengths $m$ and $n$.

\begin{table}[ht]
\centering
\caption{Coefficients for $n=4$ and $n=8$. The update uses all $2^n$
input words and counts each subsequence with its multiplicity.}\label{tab:small}
\smallskip
\begin{tabular}{@{}rrrrr@{\qquad}r@{}}
\toprule
$n$ & $k$ & $b$ & $h_{n,k}$ & $D_{n,k}$ & $a_{n,k}$\\
\midrule
4 & 2 & 6  & 88   & 32   & 192\\
4 & 3 & 4  & 141  & 43   & 172\\
\midrule
8 & 2 & 28 & 638  & 370  & 7\,288\\
8 & 3 & 56 & 855  & 665  & 22\,200\\
8 & 4 & 70 & 1\,085 & 947 & 36\,850\\
8 & 5 & 56 & 1\,409 & 1\,135 & 34\,760\\
8 & 6 & 28 & 1\,892 & 1\,164 & 18\,512\\
8 & 7 & 8  & 2\,682 & 886 & 4\,336\\
\bottomrule
\end{tabular}
\end{table}

For instance, $a_{8,2}=28\cdot370-16\cdot6\cdot32=7\,288$.
At $p=1/2$, the two truncations in Table~\ref{tab:small} give the
upper bounds $U_4(1/2)=421/1024$ and $U_8(1/2)=153579/524288$.

\section{Mutual information bounds for fixed-count channels}\label{sec:potential}
For a finite channel $W$, write $W_x$ for the conditional output
distribution given input $x$ and $PW$ for the output distribution
induced by $P$. Let $I(P,W)$ denote mutual information and
$D(P\Vert Q)$ relative entropy in bits. For any distribution $Q$
on the output alphabet,
\begin{equation}\label{eq:mix}
 \sum_x P(x) D(W_x\Vert Q)=I(P,W)+D(PW\Vert Q).
\end{equation}
If $PW\ll Q$, split the logarithm at $PW(y)$ on the support of
$P(x)W_x(y)$. Otherwise both sides are infinite, with zero-weight
rows omitted. The data processing inequality for relative entropy
and the concavity of $I(P,W)$ in $P$ will also be used~\cite{CT}.

For $n\ge1$ and $0\le k\le n$, the fixed-count channel $W_{n,k}$
chooses a uniform $k$-subset of the $n$ input positions and outputs
the corresponding bits in order. Define
\[
 I_k(P)=I(P,W_{n,k}),\qquad A_{n,k}=\max_P I_k(P),\qquad
 u_{n,k}=k-D_{n,k}/n^3 .
\]
Here $u_{n,k}$ is used for dyadic $n\ge2$ only. The maximum exists by
continuity on the input simplex. The transition probabilities of
$W_{n,k}$ are $m_{xy}/b$.
At $k=0,1,n$ the capacity is $A_{n,k}=k$, equal to $u_{n,k}$ for
dyadic $n\ge2$. For $k=1$, repeating a uniform bit $n$ times
attains one bit. The same input gives $A_{n,k}\ge1$ for every $k\ge1$.

\begin{lemma}\label{lem:integer}
Let $n\ge2$ be dyadic. For $2\le k<n$,
\begin{equation}\label{eq:slack}
 \frac{2}{n^2}\le u_{n,k}-A_{n,k}\le \frac{3n+1}{n^3}.
\end{equation}
With $P_t(x)=w_t(x)/S_t$ and $T=n^3$, the rational input law
$\overline P_k=T^{-1}\sum_{t=1}^T P_t$ satisfies
\begin{equation}\label{eq:primal}
 I_k(\overline P_k)\ge u_{n,k}-\frac{4n+1}{n^3}.
\end{equation}
For the three exceptional counts take a fixed input at $k=0$,
the uniform mixture of the two constant inputs at $k=1$ and uniform
input at $k=n$. Then~\eqref{eq:primal} holds for every $k$.
\end{lemma}

\begin{proof}
Abbreviate $W=W_{n,k}$, $A=A_{n,k}$, $Q_t=P_tW$, and
$e_t(x)=2^{D(W_x\Vert Q_t)}$. Since $Q_t(y)=B_t(y)/(bS_t)$,
the integer update is precisely
\[
                w_{t+1}(x)=\ceil{w_t(x)e_t(x)} .
\]
For any input distribution $P$, nonnegativity of $D(P\Vert P_t)$
and the update give
\begin{align}
 \log S_t &\ge H(P)+\sum_x P(x)\log w_t(x) \notag\\
 &\ge H(P)+\sum_{s=0}^{t-1}\sum_x P(x)D(W_x\Vert Q_s)
 \ge H(P)+t I(P,W).                                      \label{eq:potential}
\end{align}
For a maximizing $P$, $H(P)\ge A\ge1$. Hence $S_t\ge2^{t+1}$ and
$h_{n,k}\ge\floor{TA+1}\ge TA$.

For the upper bound, put $Z_t=\sum_x P_t(x)e_t(x)$ and
$R_t(x)=P_t(x)e_t(x)/Z_t$. Taking the $R_t$-expectation of
$\log(R_t(x)/P_t(x))=D(W_x\Vert Q_t)-\log Z_t$ and applying
\eqref{eq:mix} gives
\[
 \log Z_t=I(R_t,W)+D(R_tW\Vert Q_t)-D(R_t\Vert P_t)\le A
\]
by data processing. The ceiling adds at most one per input to the
unnormalized sum. Thus $S_{t+1}\le2^A S_t+2^n$, and iteration from
$S_0=2^n$ yields
\[
 S_T\le 2^{n+TA}\left(1+\sum_{s=1}^{T}2^{-sA}\right)
       \le 2^{n+TA+1}.
\]
Using $u_{n,k}=(h_{n,k}+2n)/T$ proves~\eqref{eq:slack}.

For the input guarantee let
$\eta_t(x)=w_{t+1}(x)/(w_t(x)e_t(x))$. Substituting the update into
$D(P_{t+1}\Vert P_t)$ and using~\eqref{eq:mix} once more gives
\begin{align*}
 \log(S_{t+1}/S_t)
 &=I(P_{t+1},W)+D(Q_{t+1}\Vert Q_t)-D(P_{t+1}\Vert P_t)\\
  &\qquad {}+\sum_xP_{t+1}(x)\log\eta_t(x)\\
 &\le I(P_{t+1},W)+\sum_xP_{t+1}(x)\log\eta_t(x).
\end{align*}
If $v=\ceil{z}$ with $z\ge1$, then $\log(v/z)\le1$ and
$v\log(v/z)\le2$. For the second inequality the case $v=1$ is immediate,
and $v\log(v/(v-1))$ decreases for $v\ge2$. Since $e_t(x)\ge1$,
the last sum is at most
\[
 \min\{1,2^{n+1}/S_{t+1}\}\le\min\{1,2^{n-t-1}\}.
\]
Summed over $t\ge0$, the last bound gives $n$ terms equal to one
and a geometric tail of sum one. Summing the information inequalities
over $0\le t<T$ and using concavity gives
\[
 T I_k(\overline P_k)
 \ge\log S_T-\log S_0-(n+1)\ge h_{n,k}-2n-1,
\]
which is~\eqref{eq:primal}.
\end{proof}

\paragraph{Bit complexity.}
Since $A_{n,k}\le k$, the proof bounds the bit length of $S_t$ by
$n+tk+2$. Intermediate products in a single update have
$O(b(n^4+n))$ bits. The counts can be tabulated by enumerating subsets,
and integer roots can be obtained by bisection. Since $b\le2^n$,
a full row of coefficients can be computed in $2^{O(n)}$ bit
operations using elementary integer arithmetic.

\section{Removing count side information at the encoder}\label{sec:counts}
An encoder without side information must choose its input before the
deletion pattern is drawn. To bound the cost of using an independent
count, consider the change in mutual information when one more bit
survives.

\begin{lemma}\label{lem:gap}
For any input law $P$ on $\bits^n$ and $1\le k\le n$,
\begin{equation}\label{eq:step}
 0\le I_k(P)-I_{k-1}(P)
 \le L_n(k),\qquad L_n(k)=1+\log\left(1+\frac{n}{n-k+1}\right).
\end{equation}
\end{lemma}
\begin{proof}
Let $X$ have law $P$ and let $Y$ be the output of $W_{n,k}$.
Independently of $X$ and the sampled positions, draw $J$ uniformly
from $\{1,\ldots,k\}$ and delete $Y_J$ to obtain $V$. Then $V$ has
the $W_{n,k-1}$ output law. The pair $(Y,J)$ and the triple
$(V,J,Y_J)$ determine one another. Since $I(X;J\mid Y)=0$,
\[
 I_k(P)-I_{k-1}(P)=I(X;J,Y_J\mid V)\le 1+I(X;J\mid V).
\]
Let $S$ be the remaining set of $k-1$ positions. Equivalently, draw
$S$ uniformly and then draw the deleted position uniformly from its
complement. The pair $(J,S)$ is independent of $X$, and $V$ is a
function of $(X,S)$. Thus $I(J;X\mid S)=0$ and
\[
 I(X;J\mid V)\le I(J;X,V)\le I(J;X,S)=I(J;S).
\]
Write $G_i$ for the number of positions outside $S$ with insertion
rank $i$, $1\le i\le k$. These gap sizes form a uniform weak
composition of $r=n-k+1$, by the bijection between subsets and gap
vectors. Conditional on $S$, the probability of $J=i$ is
$G_i/r$. In particular, $G_J\ge1$ almost surely, and
\[
 I(J;S)=\E\log(kG_J/r)
       \le\log\!\left(\frac{k}{r^2}\E\sum_i G_i^2\right).
\]
The mean of $\sum_iG_i(G_i-1)$ is $2r(r-1)/(k+1)$. Indeed, summing the
factorial moment over all compositions gives the coefficient of $z^r$ in
$2kz^2(1-z)^{-k-2}$, and there are $\binom{r+k-1}{k-1}$ compositions.
The argument of the last logarithm is therefore
\[
 \frac{k}{r}\left(1+\frac{2(r-1)}{k+1}\right)
     =\frac{k}{k+1}\left(1+\frac{n}{r}\right)
     \le 1+\frac{n}{r}.
\]
Substituting $r=n-k+1$ gives~\eqref{eq:step}.
\end{proof}

\begin{lemma}\label{lem:predict}
Let $K,L$ be independent $\bin(n,p)$ variables. For any choice of input
laws $F_0,\ldots,F_n$,
\begin{equation}\label{eq:predict}
 \E\!\left[I_K(F_K)-I_L(F_K)\right]\le 2\sqrt{np}.
\end{equation}
\end{lemma}
\begin{proof}
For $p=0,1$ the counts coincide. Otherwise write $q=1-p$.
Extend the formula for $L_n(k)$ to $k=0$. It is increasing, so the
difference is at most $(K-L)_+ L_n(K)$ by Lemma~\ref{lem:gap}.
By symmetry $\E[(K-L)_+^2]=\operatorname{Var}(K-L)/2=npq$. Also,
\[
 \E\frac{n}{n-K+1}=\frac{n(1-p^{n+1})}{(n+1)q}\le\frac1q.
\]
The function $x\mapsto(1+\log(1+x))^2$ is concave for $x\ge1/2$,
as its second derivative has the sign of $1-\ln(2(1+x))$.
Since $n/(n-K+1)\ge n/(n+1)\ge1/2$, Jensen's inequality and
Cauchy--Schwarz give the bound
$\sqrt{npq}\,(1+\log(1+1/q))$. Finally,
$\sqrt q\,(1+\log(1+1/q))\le2$ for $0<q\le1$. Its derivative has
the sign of $\ln(2(1+1/q))-2/(1+q)$, a decreasing function with
value $\ln4-1>0$ at one.
\end{proof}

\section{Operational bounds and positivity}\label{sec:operational}
For any positive integer $n$, write $W_{n,p}^{\rm del}$ for the ordinary
trace channel with survival probability $p$. Define
\[
 M_n(p)=\max_P I(P,W_{n,p}^{\rm del}),\qquad
 \pi_{n,k}(p)=\binom nk p^k(1-p)^{n-k}.
\]
The trace determines its length, which is independent of the input.
Conditioning on this length gives, for every input distribution $P$,
\[
 I(P,W_{n,p}^{\rm del})=\sum_{k=0}^n\pi_{n,k}(p) I_k(P).
\]

\begin{lemma}\label{lem:block}
With $K\sim\bin(n,p)$, every distribution $P$ on $n$-bit words satisfies
\begin{equation}\label{eq:block}
 \frac{I(P,W_{n,p}^{\rm del})-H(K)}{n}
     \le C(p)\le \frac{M_n(p)}n.
\end{equation}
In particular, $M_n(p)/n\to C(p)$.
\end{lemma}

\begin{proof}
For the converse, split a length-$s$ word into $\floor{s/n}$ full blocks
and a remainder of length less than $n$. The concatenated trace is
a function of the separate block traces. Given the input, the block
traces are independent. Subadditivity of output entropy therefore
bounds the total mutual information by the sum of the contributions
of the individual blocks, even for dependent inputs. Each full block
contributes at most $M_n(p)$, and the remainder contributes at most
its input entropy, less than $n$ bits. For $M$ equiprobable messages
and average error probability $e$, Fano's inequality gives
$(1-e)\log M\le1+\floor{s/n}M_n(p)+n$. Dividing by $s$ and taking
the limit proves the upper bound.

For achievability, keep $n$ fixed and set $W=W_{n,p}^{\rm del}$,
$Q=PW$ and $I=I(P,W)$. Draw $M$ codewords independently, each
consisting of $b'$ independent blocks with distribution $P$. For $\delta>0$, retain the vectors of $b'$ output
lengths whose probability under the product law of the block lengths
is at least $2^{-b'(H(K)+\delta)}$. There are at most
$2^{b'(H(K)+\delta)}$ such vectors. For each vector whose entries sum
to the observed length, split the trace into $y_1,\ldots,y_{b'}$
accordingly, allowing empty strings.
A candidate $x_1,\ldots,x_{b'}$ passes if for one of these splits
\[
            \prod_{i=1}^{b'}\frac{W(y_i\mid x_i)}{Q(y_i)}
                         \ge 2^{b'(I-\delta)} .
\]
Ignore any split with $Q(y_i)=0$ for some $i$. Decode to the unique
passing message and declare an error otherwise. Under the random
code ensemble, the true split has positive $Q(y_i)$ for every $i$
almost surely. By the law of large numbers for the length
self-information and the information density, the probability
that the true length vector is retained and the transmitted
codeword passes tends to one.

Condition on the transmitted message and the received trace. For
each retained split with positive denominators, a competing codeword
is independent of the trace and has law $P^{\otimes b'}$. The mean
of the likelihood ratio is one since $\sum_x P(x)W(y_i\mid x)=Q(y_i)$.
Markov's inequality and a union bound over competing codewords and
splits bound the ensemble-average probability of a false pass by
\[
             (M-1)2^{-b'(I-H(K)-2\delta)}.
\]
If $I\le H(K)$, the lower bound is immediate. Otherwise take
$0<R<(I-H(K))/n$ and choose $\delta>0$ with
$nR<I-H(K)-2\delta$. At length $s=nb'+\ell$, $0\le\ell<n$,
take $M=\floor{2^{sR}}$ and append $\ell$ fixed bits to each codeword.
For each possible number of surviving padding bits, from zero to
the smaller of $\ell$ and the received length, the decoder drops
that many trailing bits before testing the splits. This multiplies the false-pass bound by at most $n$.
The ensemble-average error thus tends to zero as $b'\to\infty$,
so a sequence of deterministic codes achieves $R$.
Maximizing the lower bound over $P$ gives
$0\le M_n(p)/n-C(p)\le H(K)/n\le\log(n+1)/n$.
\end{proof}

For dyadic $n\ge2$ consider the polynomial
\begin{equation}\label{eq:poly}
 V_n(p)=\frac1n\sum_{k=0}^n\pi_{n,k}(p)u_{n,k}
       =p-\frac1{n^4}\sum_{k=0}^n\pi_{n,k}(p)D_{n,k}.
\end{equation}
Maximizing separately at each output length gives
\[
 C(p)\le\frac{M_n(p)}n\le\frac1n\sum_{k=0}^n\pi_{n,k}(p)A_{n,k}
       \le V_n(p)
\]
by~\eqref{eq:block} and Lemma~\ref{lem:integer}. For the lower bound
use the single block input distribution
\begin{equation}\label{eq:source}
            P^{(n,p)}=\sum_{k=0}^n\pi_{n,k}(p)\overline P_k .
\end{equation}
To draw a block for the random codebook, sample $K\sim\bin(n,p)$
and then draw the input according to $\overline P_K$. The actual
output length $L\sim\bin(n,p)$ is independent of $K$. By concavity in the input distribution,
Lemma~\ref{lem:predict} and~\eqref{eq:primal},
\begin{align*}
 I(P^{(n,p)},W_{n,p}^{\rm del})
 &\ge \E I_L(\overline P_K)\\
 &\ge \E I_K(\overline P_K)-2\sqrt{np}\\
 &\ge nV_n(p)-2\sqrt{np}-(4n+1)/n^3 .
\end{align*}
Applying Lemma~\ref{lem:block} proves~\eqref{eq:tail} with $V_n$ in
place of $U_n$. The decoder observes only the concatenated trace.

\subsection{Splitting a block}
Let $n=2m$ and fix $0\le k\le n$. In a uniform $k$-subset of $2m$ positions,
the count $J$ in the first half has law
\[
 \Prb(J=i)=\frac{\binom mi\binom m{k-i}}{\binom{2m}k}.
\]
The second count is $k-J$. The split $J$ is independent of the input.
Given $J$, the two position sets are independent and uniform within
their halves. Revealing $J$ to the decoder separates the traces.
The same entropy bound as in Lemma~\ref{lem:block} gives
\begin{equation}\label{eq:split}
 A_{2m,k}\le \E[A_{m,J}+A_{m,k-J}].
\end{equation}
Positivity of $a_{n,k}$ requires a strict version of~\eqref{eq:split}
for the rounded bounds $u_{n,k}$.

\begin{lemma}\label{lem:positive}
If $n=2m\ge4$ is dyadic and $2\le k<n$, then
\begin{equation}\label{eq:positive}
            u_{n,k}<\E[u_{m,J}+u_{m,k-J}].
\end{equation}
For $k=0,1,n$ equality holds.
\end{lemma}
\begin{proof}
Call a count in a half interior if it lies between $2$ and $m-1$.
Suppose first that $m\ge4$. The probability of at least one interior
count is at least $3/7$. When $k=2$ this probability is
$(m-1)/(2m-1)\ge3/7$. For $3\le k<2m$, two counts in $\{0,1,m\}$ can
only sum to $m$ or $m+1$. In those cases the exceptional probabilities
are $2/\binom{2m}m$ and $2(m+1)/\binom{2m}m$, respectively.
Both are at most $1/7$ for $m\ge4$, by the ratio of consecutive central
binomial coefficients.

Write $\rho_{n,k}=u_{n,k}-A_{n,k}$. By~\eqref{eq:slack} and the preceding
probability estimate,
\[
 \E[\rho_{m,J}+\rho_{m,k-J}]
 \ge\frac{3}{7}\frac{2}{m^2}
 =\frac{24}{7n^2}
 >\frac{3+1/n}{n^2}\ge\rho_{n,k}.
\]
Together with~\eqref{eq:split} this proves~\eqref{eq:positive}.

For $n=4$ it suffices to show $u_{4,k}<k$ for $k=2,3$. Use the
distribution $Q=(1/3,1/6,1/6,1/3)$ on $00,01,10,11$. Every row of
$W_{3,2}$ has divergence at most $\log3$ from $Q$. The constant rows
give $\log3$, the four nonconstant rows with adjacent equal bits give $4/3$,
and the alternating rows give $2/3$. Thus $A_{3,2}\le\log3$ by~\eqref{eq:mix}.
The composition of $W_{4,3}$ and $W_{3,2}$ is $W_{4,2}$, so data
processing gives $A_{4,2}\le A_{3,2}$. For $k=3$, reveal whether
the last bit survives. This indicator is independent of the input.
With probability $3/4$ the decoder observes the last bit and the output
of $W_{3,2}$ on the first three bits. Otherwise it observes the first
three bits. Hence
$A_{4,3}\le\tfrac34(1+A_{3,2})+\tfrac14\cdot3$.
In either case $k-A_{4,k}\ge\tfrac34\log(4/3)>13/64$, and $13/64$
is the upper bound on $u_{4,k}-A_{4,k}$ in~\eqref{eq:slack}.
The boundary cases follow from $u_{m,0}=0$, $u_{m,1}=1$ and
$u_{m,m}=m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $2\le k<n$, the identities $n=2m$ and $J\overset{\rm law}=k-J$ give
\begin{equation}\label{eq:diff}
 a_{n,k}= n^3\binom nk\bigl(\E[u_{m,J}+u_{m,k-J}]-u_{n,k}\bigr).
\end{equation}
Indeed, expanding $u$ gives~\eqref{eq:a}, with factor $2(n/m)^3=16$.
Lemma~\ref{lem:positive} gives $a_{n,k}>0$. Divide~\eqref{eq:diff}
by $n^4\binom nk$ and average over the binomial total count. At
$k=0,1,n$ the difference of the two bounds vanishes. Both marginal
half counts have law $\bin(m,p)$, so
\[
 V_m(p)-V_n(p)=\frac1{n^4}\sum_{k=2}^{n-1}a_{n,k}p^k(1-p)^{n-k}.
\]
As $V_2(p)=p$, summing through degree $N$ gives $U_N=V_N$.
The bound already proved for $V_N$ gives~\eqref{eq:tail} and identifies
the limit with operational capacity. Every term subtracted is nonnegative,
so the same bound controls the absolute tail, uniformly in $p$.
\end{proof}

\subsection{Strictness before rounding}\label{sec:strict}
For $2\le k<2m$, no single input distribution on the first half
maximizes mutual information at every feasible half count. This
forces strict inequality in~\eqref{eq:split} even before rounding.

\begin{proposition}\label{prop:strict}
For $m\ge2$ and $2\le k<2m$,
\[
 A_{2m,k}<\E[A_{m,J}+A_{m,k-J}].
\]
\end{proposition}
\begin{proof}
Suppose equality holds and take a maximizing input for $W_{2m,k}$.
The first half has the same marginal law $P_1$ for every split,
since $J$ is independent of the input.
For each feasible $i$, the deficit $A_{m,i}-I(P_1,W_{m,i})$ is
nonnegative. Equality in~\eqref{eq:split} forces the weighted
sum of these deficits to vanish, so $P_1$ must attain $A_{m,i}$ for every such $i$.

For $2\le k\le m+1$ the possible first counts include one and two.
Attaining one bit at count one requires the output to be determined by
the input, so only constant words can have positive probability. These
words convey at most one bit at count two. Yet $A_{m,2}>1$. To see this,
use the equiprobable constant words with total mass $1-\eps$ and a
nonconstant word with mass $\eps$. If $a>0$ is the probability that the
latter outputs two different bits, the output entropy is
$1+a\eps\log(1/\eps)+O(\eps)$, while the conditional entropy is at most
$2\eps$.

For $m+1<k<2m$ the possible first counts include $m$ and $m-1$.
The identity channel at count $m$ requires uniform input. At count
$m-1$ the same input gives uniform output, but some rows have positive
entropy and both constant rows have zero entropy. Move a small amount
of mass from a positive-entropy row to a constant row. The output
entropy has zero first derivative at the uniform law, whereas the
conditional entropy decreases to first order. Hence the uniform input
cannot attain $A_{m,m-1}$.
\end{proof}

\section{An expansion using logarithms of algebraic numbers}\label{sec:alg}
Replacing $u_{n,k}$ by the exact fixed-count capacities $A_{n,k}$
gives a second expansion of $p-C(p)$. Each coefficient is the
logarithm of a positive algebraic number. For $n=4$, both
coefficients can be evaluated explicitly.

\subsection{A finite system of polynomial equations and inequalities}
For $n\ge1$ and $0\le k\le n$, let $m_{xy}$ and $b$ be the subsequence counts and their common
row sum, including the trivial rows for $k=0,1,n$. For positive $v_y$ put
\[
    c_x=\prod_{y:m_{xy}>0}m_{xy}^{m_{xy}},
    \qquad f_x(v)=\prod_{y:m_{xy}>0}v_y^{m_{xy}} .
\]
Consider the following constraints on real variables $v_y$ and $t_x$.
\begin{equation}\label{eq:cert}
 \begin{gathered}
  t_x\ge0,\qquad v_y=\sum_x m_{xy}t_x>0,\\
  f_x(v)\ge c_x,\qquad t_x\bigl(f_x(v)-c_x\bigr)=0 .
 \end{gathered}
\end{equation}

\begin{lemma}\label{lem:cert}
System~\eqref{eq:cert} has a solution. Every solution gives the same
number $z_{n,k}=\sum_x t_x$, which is algebraic and satisfies
$\log z_{n,k}=A_{n,k}$.
\end{lemma}
\begin{proof}
Given a solution, put $z=\sum_x t_x$. Since $\sum_yv_y=bz>0$,
$P(x)=t_x/z$ and $Q(y)=v_y/(bz)$ are probability distributions.
Then $Q=PW_{n,k}$ and for every row,
\[
 D(W_x\Vert Q)=\log z+\frac1b\log\frac{c_x}{f_x(v)}\le\log z,
\]
with equality on the support of $P$. Equation~\eqref{eq:mix} proves
both the upper bound for all input laws and attainment for $P$.

Conversely, take a maximizing $P$ and its output $Q$. The latter has full
support since every column is accessible. If a column were missing,
mixing in mass $\eps$ on a row reaching it would increase output entropy
by at least $c\eps\log(1/\eps)+O(\eps)$ for some $c>0$, and change the
conditional entropy by only $O(\eps)$. Differentiating mutual information
from $P$ toward point mass at $x$ gives $D(W_x\Vert Q)-A_{n,k}\le0$.
Its $P$-average is zero, so there is equality on the support.
Consequently $t_x=2^{A_{n,k}}P(x)$ and $v_y=b\,2^{A_{n,k}}Q(y)$ solve
\eqref{eq:cert}. Adjoin $z=\sum_x t_x$ to the system and eliminate
$v$ and $t$ by real quantifier elimination~\cite{BPR}. The resulting
univariate sign conditions over the rationals define a singleton.
At least one nonzero polynomial must vanish there, since otherwise
all signs would be constant on a neighborhood. Thus $z_{n,k}$ is
algebraic and can be found by real root isolation.
\end{proof}

For $n=2m\ge4$ and $0\le k\le n$, define the positive algebraic number
\begin{equation}\label{eq:factor}
 G_{n,k}=\frac{\displaystyle
       \prod_{i=0}^m z_{m,i}^{\,2\binom mi\binom m{k-i}}}
             {z_{n,k}^{\,\binom nk}}.
\end{equation}

\begin{theorem}\label{thm:alg}
For $2\le k<n$, $G_{n,k}>1$. For every $0\le p\le1$,
\begin{equation}\label{eq:alg}
 C(p)=p-\sum_{j=2}^\infty 2^{-j}
       \sum_{k=2}^{2^j-1} \bigl(\log G_{2^j,k}\bigr)p^k(1-p)^{2^j-k}.
\end{equation}
For $N=2^J$, $J\ge2$, the remainder after degree $N$ is at most
$2\sqrt{p/N}+H(\bin(N,p))/N$.
\end{theorem}

\begin{proof}
The logarithm of~\eqref{eq:factor} is $\binom nk$ times the difference
between the right and left sides of~\eqref{eq:split}. It is strictly
positive by Proposition~\ref{prop:strict}. The coefficient in the loss
at $n=2^j$ is $n^{-1}\log G_{n,k}=\log(G_{n,k}^{1/n})$.
As in~\eqref{eq:diff}, the truncated expression in~\eqref{eq:alg}
telescopes to $\widetilde U_N(p)=N^{-1}\sum_k\pi_{N,k}(p)A_{N,k}$,
which is at least $C(p)$. Choose $F_k$ attaining $A_{N,k}$ and use
the input distribution $\sum_k\pi_{N,k}(p)F_k$. By concavity and
Lemma~\ref{lem:predict}, its mutual information is at least
$N\widetilde U_N(p)-2\sqrt{Np}$. Lemma~\ref{lem:block} gives the
claimed remainder bound.
\end{proof}

\subsection{Two survivors at any input length}\label{sec:two}
The fixed-count capacity $A_{n,2}=\log z_{n,2}$ can be evaluated
explicitly for every integer $n\ge2$.

\begin{proposition}\label{prop:two}
Take $a=\floor{n/2}$, $b'=n-a$, and put
\[
 (r,s,t)=\frac{(a(a-1),\,2ab',\,b'(b'-1))}{n(n-1)},\qquad
                  w=2^{-H(r,s,t)/s}.
\]
Then $z_{n,2}=2(1+w)$ and, in particular,
$\lim_{n\to\infty} A_{n,2}=\log(9/4)$.
\end{proposition}

\begin{proof}
For a word with $l$ zeros and $n-l$ ones, let $(r_l,s_l,t_l)$ denote
the same triple with those counts. The probabilities of $00$ and $11$
are $r_l,t_l$ and the remaining mass $s_l$ is shared by $01$ and $10$.
Merging $01$ and $10$ gives the entropy lower bound $H(r_l,s_l,t_l)$.
Equality holds for a word consisting of two constant runs, since
only one of $01$ and $10$ is then possible. The required comparison
is
\begin{equation}\label{eq:bal}
  \frac{H(r_l,s_l,t_l)}{s_l}\ge\frac{H(r,s,t)}{s},
              \qquad 1\le l\le n-1 .
\end{equation}
Assume~\eqref{eq:bal} and let $Q=(1,w,w,1)/(2+2w)$ in lexicographic
order. Write $W=W_{n,2}$. For a nonconstant input $x$,
\[
 D(W_x\Vert Q)=\log(2+2w)-H(W_x)-s_l\log w\le\log(2+2w).
\]
Equality holds for $0^a1^{b'}$ and its complement. The two constant
words also give equality by direct substitution. Assign total mass
$w/((1+w)s)$ to the two nonconstant words and the remaining mass
to the two constants, dividing each mass equally within its pair.
This is feasible since $s>1/2$ and $w\le1$. Each of $01$ and $10$
then has probability $w/(2+2w)$, and symmetry gives equal mass
to $00$ and $11$. Thus the induced law is $Q$, proving the formula
by~\eqref{eq:mix}. The triple tends to $(1/4,1/2,1/4)$, so $w\to1/8$.

By symmetry, it suffices to prove~\eqref{eq:bal} for $1\le l\le n/2$.
For $n\ge4$, extend the ratio to real $2\le x\le n/2$ and set
$y=n-x$, $u=(x-1)/(2y)$, $v=(y-1)/(2x)$ and
$T=1+u+v=n(n-1)/(2xy)$. The three probabilities are
$(u,1,v)/T$, so the entropy ratio in nats is
$T\ln T-u\ln u-v\ln v$. Its derivative
with respect to $x$ equals
\[
 \frac{n-1}{2x^2y^2}
 \left(x^2\ln\frac{n(n-1)}{x(x-1)}
       -y^2\ln\frac{n(n-1)}{y(y-1)}\right).
\]
The bracket is nonpositive. To verify the sign, divide it by $n^2$,
fix $z=x/n\le1/2$, and regard the result as a function of $\eta=1/n$.
Its derivative is
\[
 \frac{z(1-z)}{1-\eta}
 \left(\frac{z}{z-\eta}-\frac{1-z}{1-z-\eta}\right)\ge0.
\]
For fixed $z$, the constraint $x\ge2$ gives $\eta\le z/2$. Hence
the normalized bracket is largest at $\eta=z/2$, corresponding to
$x=2$. There the desired sign is equivalent to $g(y)\ge0$ for $y\ge2$,
where
\[
 g(y)=y^2\ln\frac{(y+2)(y+1)}{y(y-1)}
          -4\ln\frac{(y+2)(y+1)}2 .
\]
Since $g(2)=0$, it suffices to check the derivative. Applying
$\ln((b+1)/(b-1))\ge2/b$ for $b>1$ at $b=y+1$ and $b=y$ gives
\[
 g'(y)=2y\ln\frac{(y+2)(y+1)}{y(y-1)}
       -4-\frac{3}{y+1}-\frac{1}{y-1}
 \ge \frac{4y-3}{y+1}-\frac{1}{y-1}>0 .
\]
Thus the ratio is minimized among $l\ge2$ on this half at $l=a$.

For $l=1$ the ratio in bits is $h_2(2/n)/(2/n)$. It increases with
$n$ since $(h_2(t)/t)'=\log(1-t)/t^2<0$ for $0<t<1$.
The balanced ratio is at most $(h_2(s)+1-s)/s<3$. For $n\ge7$ the
ratio at $l=1$ exceeds three, since $7^7>256\cdot5^5$.
For $n=5,6$, write $h=h_2(2/5)$. Then $s=3/5$, and strict concavity
gives $h>4/5$. Thus the ratio at $l=1$ is at least $5h/2$,
which exceeds $(5h+2)/3$, an upper bound for the balanced ratio.
For $n=4$ the balanced ratio is $\tfrac32\log 3-\tfrac12<2$, the
value at $l=1$. For $n=2,3$ all admissible counts agree by symmetry.
This proves~\eqref{eq:bal}.
\end{proof}

\subsection{The degree-four term}
Proposition~\ref{prop:two} gives $z_{4,2}=2(1+\sqrt{2/27})$.
For three survivors set $t_x=1$ on $0000,1111$, put $t_x=3/4$ on
$0011,1100$ and $t_x=1/2$ on $0110,1001$. Set all other $t_x$ to zero.
Then $v=(4,2,1,2,2,1,2,4)$ in lexicographic order. Reversal and
bitwise complementation preserve the two products, so the following
six rows verify~\eqref{eq:cert} for all sixteen inputs.
\[
\begin{array}{c|rrrrrr}
x &0000&0001&0010&0011&0101&0110\\ \hline
f_x(v)&256&32&8&16&4&4\\
c_x&256&27&4&16&1&4
\end{array}
\]
It follows that $z_{4,3}=9/2$. Thus the first loss in~\eqref{eq:alg} is
\[
 \frac32\log\!\left(\frac{2}{1+\sqrt{2/27}}\right)p^2(1-p)^2
       +\log(16/9)\,p^3(1-p).
\]
At $p=1/2$ this gives $\widetilde U_4(1/2)\simeq0.3869284$, below
$U_4(1/2)=421/1024$. More generally, Lemma~\ref{lem:integer} gives
$0\le U_N(p)-\widetilde U_N(p)\le(3N+1)/N^4$ for dyadic $N\ge4$.

\section{A quadratic remainder at high deletion rates}\label{sec:edge}
The ratio $C(p)/p$ is the capacity per surviving bit. Dalai~\cite{Dalai}
proved that it has a limit $\kappa$ as $p\downarrow0$, and Rahmati
and Duman~\cite{RD} proved that it is nondecreasing in $p$.
The next bound quantifies the convergence to $\kappa$.
Set $\lambda(p)=-\ln(1-p)$.

\begin{theorem}\label{thm:edge}
Let $\kappa=\lim_{p\downarrow0} C(p)/p$ and $B=\log(8e^2)$. For $0<p<1$,
\begin{equation}\label{eq:quad}
 0\le C(p)-\kappa p\le(\kappa+B)\bigl(\lambda(p)-p\bigr)
                  \le\frac{(1+B)p^2}{2(1-p)}.
\end{equation}
In particular $0\le C(p)-\kappa p\le7p^2$ for $0<p\le1/2$.
\end{theorem}

Channel composition relates deletion channels to repetition
channels~\cite{MD,AD}. Here two copies of each input bit are sent
through a deletion channel. Charging the full entropy of the duplication pattern would
introduce a logarithmic factor at low survival probabilities. A tighter
bound uses the reduction in the conditional entropy of this pattern
when the input is revealed. The logarithmic terms in the two entropy
bounds cancel.

\begin{lemma}\label{lem:dup}
Let $X$ have any distribution on $\bits^n$. Form
$X_1X_1\cdots X_nX_n$ and retain each of the $2n$ positions with
probability $s\in(0,1)$, independently of one another and of $X$, to
obtain $Z$. Form $Y$ by taking, in order, one copy of each $X_j$
for which at least one member of pair $j$ survives. Then
\begin{equation}\label{eq:dup}
 I(X;Y)-I(X;Z)
 \le ns^2\log\!\left(8e^2+\frac{4e^2}{ns}\right).
\end{equation}
\end{lemma}

\begin{proof}
Let $R=|Z|$ and write $T_1<\cdots<T_R$ for the retained positions in
the doubled word. Use a flag $F_i$ for each output position. It equals
one if $i\ge2$ and $(T_{i-1},T_i)=(2j-1,2j)$ for some $j$, and zero
otherwise. Deleting the flagged positions from $Z$ gives $Y$. Hence
$I(X;Y)\le I(X;Z,F)=I(X;Z)+I(X;F\mid Z)$ and
\begin{equation}\label{eq:flags}
 I(X;Y)-I(X;Z)\le H(F\mid Z)-H(F\mid X,Z).
\end{equation}
Given $Z$, the number $R$ of flags is known. Use the product
$\operatorname{Bernoulli}(s/2)$ law on $R$ bits as a reference law.
Since $\E R=2ns$ and $\E\sum_iF_i=ns^2$, the expected cross-entropy
is $-ns^2\log(s/2)-(2ns-ns^2)\log(1-s/2)$. Thus
\begin{equation}\label{eq:cross}
 H(F\mid Z)\le 2ns\,h_2(s/2)\le ns^2\log(2e/s),
\end{equation}
where the last inequality uses $h_2(a)\le a\log(e/a)$ for $0<a<1$.

For the second entropy in~\eqref{eq:flags}, fix $X=x$ and $Z=z$ of
positive joint probability. All embeddings of $z$ in the doubled word
are equiprobable, since each corresponding mask has probability
$s^R(1-s)^{2n-R}$. Let $T_{-i}$ consist of all retained positions
except $T_i$. These positions determine $F_1,\ldots,F_{i-1}$, so
\[
 H(F_i\mid x,z,F_1,\ldots,F_{i-1})\ge H(F_i\mid x,z,T_{-i}).
\]
Given $T_{-i}$, the position $T_i$ is uniform among the $M_i$ positions
carrying $z_i$ strictly between $T_{i-1}$ and $T_{i+1}$, with sentinels
$0$ and $2n+1$. At most one candidate gives $F_i=1$. If it exists,
the conditional entropy is $h_2(1/M_i)\ge(\log M_i)/M_i$.
Otherwise $F_i=0$ with certainty. In both cases the entropy is
at least the conditional expectation of $F_i\log M_i$ given
$x,z,T_{-i}$. Summing the chain rule bounds and averaging gives
\begin{equation}\label{eq:candidates}
 H(F\mid X,Z)\ge \E\sum_{i=1}^R F_i\log M_i .
\end{equation}

Now condition only on $X=x$. Draw $J$ uniformly from $\{1,\ldots,n\}$ independently of
the mask. Condition on both members of pair $J$ surviving. This event
has probability $s^2$ for every $J$, so $J$ remains uniform. Given $J$,
all other positions are retained independently with probability $s$.
Let $M$ be the candidate count for the second member of this pair.
Summing over the $n$ pairs gives
\[
 \E\left[\sum_{i=1}^R F_i\log M_i\,\middle|\, X=x\right]
     =ns^2\,\E\log M,
\]
where the expectation on the right is under the conditional
experiment. For every integer $t\ge1$,
\begin{equation}\label{eq:small}
                 \Prb(M\le t)\le (4s+2/n)t.
\end{equation}
For a fixed $j$, let $j'$ be the $t$th later occurrence of $x_j$ in the
original word. At most $2t$ choices of $j$ lack such an occurrence.
Otherwise, if none of the positions $2j+1,\ldots,2j'$ survive, the
candidate set contains $2j$ and both copies of at least $t$ more
occurrences. Thus the conditional probability of $M\le t$ is at most
$2s(j'-j)$. For either symbol, write its occurrence positions as
$r_1<\cdots<r_a$. Then $\sum_{\ell=1}^{a-t}(r_{\ell+t}-r_\ell)\le tn$,
since each consecutive gap occurs at most $t$ times. Summing for the two
symbols and dividing by $n$ proves~\eqref{eq:small}.

Set $\alpha=4s+2/n$. For $V$ uniform on $(0,1)$, \eqref{eq:small}
implies that $M$ stochastically dominates $V/\alpha$, by rounding any
real threshold down to an integer. Integrating the logarithm gives
\[
             \E\log M\ge\int_0^1\log(v/\alpha)\,dv
                          =\log(1/\alpha)-\log e .
\]
The bound holds for every $x$. Substituting it in~\eqref{eq:candidates}
and then using~\eqref{eq:flags} and~\eqref{eq:cross} gives an upper
bound of $ns^2\log(2e^2\alpha/s)$. Since $2e^2\alpha/s=8e^2+4e^2/(ns)$,
this is~\eqref{eq:dup}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edge}]
For $0<s<p\le1$, first retain positions with probability $s/p$,
then retain each survivor with probability $p$. Reveal the first
mask to the decoder. The mask is independent of the input. Given a
mask of weight $\ell$, the second channel depends on the input only
through the selected $\ell$-bit subword. Its mutual information is
at most $M_\ell(p)$. Hence $M_n(s)\le\E M_L(p)$, where
$L\sim\bin(n,s/p)$ and $M_0(p)=0$.
Since $M_\ell(p)/\ell\to C(p)$ and $M_\ell(p)\le\ell$, division by $n$
gives $C(s)\le(s/p)C(p)$. Indeed, lengths below any fixed threshold
contribute $o(1)$ after division, and the remaining ratios converge
uniformly as the threshold increases. Thus $0\le\kappa\le C(p)/p\le1$.

Fix $0<s<1$ and take $p=2s-s^2$ in Lemma~\ref{lem:dup}. Each pair
contributes one bit to $Y$ with probability $p$, independently across
pairs. Choose $X$ attaining $M_n(p)=I(X;Y)$. Since doubling is
injective, $I(X;Z)$ equals the mutual information between the doubled
input and $Z$, which is at most $M_{2n}(s)$. Dividing~\eqref{eq:dup}
by $n$ and letting $n\to\infty$ gives
\[
                         C(2s-s^2)\le2C(s)+Bs^2 .
\]
Put $p_i=1-\exp(-2^{-i}\lambda(p))$. Then $p_0=p$ and
$p_i=2p_{i+1}-p_{i+1}^2$. Since $2^ip_{i+1}^2=2^{i+1}p_{i+1}-2^ip_i$,
iteration gives
\begin{align*}
 C(p)&\le 2^r C(p_r)+B\sum_{i=0}^{r-1}2^i p_{i+1}^2\\
     &=2^r C(p_r)+B(2^r p_r-p).
\end{align*}
As $r\to\infty$, $2^rp_r\to\lambda(p)$ and $C(p_r)/p_r\to\kappa$.
Subtracting $\kappa p$ gives the upper bound
$(\kappa+B)(\lambda(p)-p)$. The remaining estimates follow from
$\lambda(p)-p=\int_0^p t/(1-t)\,dt\le p^2/(2(1-p))$,
$\kappa\le1$ and $1+B<7$.
\end{proof}

\begin{corollary}\label{cor:slope}
For $r\ge1$ put $p_r=2^{-r}$, $N_r=2^{3r}$ and
$b_r=U_{N_r}(p_r)/p_r$. Then
\[
 \kappa=b_1+\sum_{r=1}^{\infty}(b_{r+1}-b_r),\qquad
 0\le b_r-\kappa\le
 9\,2^{-r}+(3r+1)2^{-2r}+5\cdot2^{-8r}.
\]
All $b_r$ are explicit dyadic rationals and the series converges absolutely.
\end{corollary}
\begin{proof}
Apply~\eqref{eq:tail} at $(N_r,p_r)$ and divide by $p_r$.
The three resulting terms are at most $2^{1-r}$,
$(3r+1)2^{-2r}$ and $5\cdot2^{-8r}$, respectively.
Theorem~\ref{thm:edge} contributes at most $7\cdot2^{-r}$.
Each $b_r$ is dyadic because~\eqref{eq:main} is truncated at a finite
level, $p_r$ is dyadic, and $1/p_r=2^r$. The displayed bounds imply
$b_r\to\kappa$ and $\sum_r|b_r-\kappa|<\infty$. Thus the telescoping
series converges absolutely, since
$|b_{r+1}-b_r|\le |b_{r+1}-\kappa|+|b_r-\kappa|$.
\end{proof}

\paragraph{Order of limits.}
For fixed $N$, every term in $p-U_N(p)$ contains a factor $p^2$,
so $U_N(p)/p\to1$ as $p\downarrow0$. Monotonicity gives
$\kappa\le2U_4(1/2)=421/512<1$. The two limits therefore do not
commute. The diagonal sequence in Corollary~\ref{cor:slope} recovers
$\kappa$ from the same coefficients.

\section{A Bernoulli factory for the capacity}\label{sec:factory}
Suppose the available observations are independent
$\operatorname{Bernoulli}(p)$ bits, with $p$ unknown. A \emph{Bernoulli
factory} reads these bits, stops almost surely, and returns a bit
whose mean is a prescribed function of $p$. In this simulation the
target mean is $C(p)$, and the bits are sampled independently of
any transmission over the deletion channel.

\begin{theorem}\label{thm:factory}
There is a deterministic rule using only the input bits and integer
operations that, for every $0<p<1$, stops almost surely and returns one
with probability $C(p)$. For each dyadic $n\ge2$, its stopping time $\tau$ satisfies
\begin{equation}\label{eq:stop}
       \Prb_p(\tau>n)\le128\sqrt{p/n}+2/n+p^n.
\end{equation}
Let $b_{n,k}$ count the strings of length $n$ and Hamming weight $k$
that first receive the decision $1$ at time $n$. For $0<p<1$,
\[
 C(p)=\sum_{j\ge1}\sum_{k=0}^{2^j} b_{2^j,k}\,p^k(1-p)^{2^j-k}.
\]
\end{theorem}

The nested polynomial construction of Nacu and Peres
\cite[Proposition~3]{NP} requires compatible lower and upper counts.
For $k\ge1$ put $\beta(k)=(1-128/\sqrt{k})_+$ and set $\beta(0)=0$.
Define $v_{n,k}=u_{n,k}/n$. Lemma~\ref{lem:integer} gives
$v_{n,k}\ge0$. Induction from $n=2$ using Lemma~\ref{lem:positive}
and $\E J=k/2$ for the half count gives $v_{n,k}\le k/n$.

\begin{lemma}\label{lem:lowercount}
Let $n=2m\ge4$ be dyadic, $0\le k\le n$, and let $J$ be the
half count in~\eqref{eq:split}. Then
\[
   \E[\beta(J)v_{m,J}]\le\beta(k)v_{n,k}
                  \le v_{n,k}\le\E[v_{m,J}].
\]
\end{lemma}
\begin{proof}
The last two inequalities follow from $0\le\beta(k)\le1$ and
Lemma~\ref{lem:positive}. For $k\le128^2$ the first holds because
$J\le k$ and both factors $\beta(J)$ and $\beta(k)$ vanish.
For larger $k$, first bound the loss at a split by
\begin{equation}\label{eq:drift}
 \Delta=\E[u_{m,J}+u_{m,k-J}]-u_{n,k}\le3\sqrt k .
\end{equation}
Write $\theta=k/n$ and let $J'$ be an independent copy of $J$.
For each prediction $J'=i$, use independent input halves attaining
$A_{m,i}$ and $A_{m,k-i}$. Under this fixed product distribution,
revealing $J$ to the decoder increases mutual information by at most
$H(J)$. Given $J$, the two halves form a product channel with a
product input, so their mutual information is additive. Averaged over $J,J'$, the first half loses at most
$\E[(J'-J)_+ L_m(J')]$ relative to $\E A_{m,J'}=\E A_{m,J}$,
by Lemma~\ref{lem:gap}. The second half has the same bound by symmetry.

For $\theta<1$, the hypergeometric variance gives
$\E[(J'-J)_+^2]=\operatorname{Var}(J)\le(k/2)(1-\theta)$.
Moreover,
\[
 \E\frac{m}{m-J+1}\le \frac{m}{m+1}\,
       \frac{\binom{2m+1}{k}}{\binom{2m}{k}}
       \le\frac1{1-\theta}.
\]
The first inequality uses
$\binom mi/(m-i+1)=\binom{m+1}i/(m+1)$ and Vandermonde's identity.
The Jensen and Cauchy--Schwarz estimates of Lemma~\ref{lem:predict}
therefore bound the loss in each half by $\sqrt{2k}$. At $\theta=1$
the split is deterministic. For each prediction the mutual information
without the split is at most $A_{n,k}\le u_{n,k}$. Average over
predictions, use $H(J)\le\log(k+1)$, and include the two half-block
rounding bounds from~\eqref{eq:slack}. This gives
\[
 \Delta\le 2\sqrt{2k}+\log(k+1)+2(3m+1)/m^3\le3\sqrt{k},
\]
where $\log(k+1)/\sqrt k$ is decreasing and below $1/8$ for
$k\ge2^{14}$, and $m\ge k/2$ gives $2(3m+1)/m^3<10^{-6}$.

The lower count uses the bound $A_{m,j}\ge j/10$ for $6144\le j\le m$.
Take $r=15j/(16m)$ and $L\sim\bin(m,r)$. By the lower bound
$C(r)\ge r/9$~\cite{MD,CR} and Lemma~\ref{lem:block},
$mr/9\le M_m(r)$. For any input law $P$, Lemma~\ref{lem:gap} gives
$I_L(P)\le A_{m,j}$ on $\{L\le j\}$, and $I_L(P)\le L$ otherwise.
It follows that
\[
 \frac{mr}{9}\le M_m(r)\le A_{m,j}+\E[L\ind_{\{L>j\}}].
\]
For $L'\sim\bin(m-1,r)$, the last expectation is
$mr\Prb(L'\ge j)$ by the binomial identity
$\ell\binom m\ell=m\binom{m-1}{\ell-1}$. With $t=\ln(16/15)$,
\[
 \Prb(L'\ge j)\le e^{-tj}(1+r/15)^{m-1}
 \le\exp[-j(t-1/16)]\le e^{-j/512},
\]
since $-\ln(1-x)\ge x+x^2/2$ at $x=1/16$.
Thus $A_{m,j}\ge(15j/16)(1/9-e^{-12})>j/10$.

Since $\operatorname{Var}(J)=k(n-k)/(4(n-1))\le k/4$, Chebyshev's
inequality gives $\Prb(3k/8\le J\le5k/8)\ge1-16/k$. On this event
each half count $j$ exceeds $6144$, and
\[
 \beta(k)-\beta(j)\ge
 \min\bigl\{\beta(k),\,128(\sqrt{8/5}-1)/\sqrt k\bigr\}
 \ge \beta(k)\,32/\sqrt k.
\]
Indeed, either $\beta(j)=0$ or the difference is at least
$128(\sqrt{8/5}-1)/\sqrt{k}$. Here $128(\sqrt{8/5}-1)>32$ and
$\sqrt k>128$. Adding the two contributions on this event uses
$u_{m,j}\ge j/10$ and $J+(k-J)=k$. Outside the event the contributions
are nonnegative. By symmetry,
\begin{align*}
 2\E[(\beta(k)-\beta(J))u_{m,J}]
 &\ge (1-16/k)\,\beta(k)\,\frac{32}{\sqrt k}\,\frac{k}{10}\\
 &\ge 3\beta(k)\sqrt{k}\ge\beta(k)\Delta .
\end{align*}
Substituting $\Delta=2\E u_{m,J}-u_{n,k}$ gives
$2\E[\beta(J)u_{m,J}]\le\beta(k)u_{n,k}$. Division by $n=2m$
proves the first inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:factory}]
At length $n$ and weight $k$ define the integer counts
\begin{equation}\label{eq:stoppingcounts}
 l_{n,k}=\floor{\binom nk\beta(k)v_{n,k}},\qquad
 r_{n,k}=\ceil{\binom nk v_{n,k}}.
\end{equation}
The floor can be computed by integer comparisons after clearing
denominators and squaring nonnegative quantities. Among the
$\binom nk$ strings of weight $k$, exactly $l_{n,k}$ are to have
been accepted and $\binom nk-r_{n,k}$ rejected by time $n$.
At $n=2$ the initial counts are
$(l_{2,0},l_{2,1},l_{2,2})=(0,0,0)$ and
$(r_{2,0},r_{2,1},r_{2,2})=(0,1,1)$.
At each subsequent dyadic length $n=2m$, previous decisions are
retained on all extensions. Lemma~\ref{lem:lowercount} and integer
rounding give
\[
 \sum_i\binom m{k-i}l_{m,i}\le l_{n,k}
 \le r_{n,k}\le\sum_i\binom m{k-i} r_{m,i}.
\]
Let $L$ and $R$ denote the outer sums. The left sum is an integer at
most the argument of the floor in~\eqref{eq:stoppingcounts}, and the
right sum is an integer at least the argument of the ceiling.
There are $R-L$ undecided strings of weight $k$. Among them, in lexicographic
order, accept the first $l_{n,k}-L$ and reject the last $R-r_{n,k}$.
These sets are disjoint since $l_{n,k}\le r_{n,k}$. At length two
use the same convention with $L=0$ and $R=\binom 2k$.
In particular, $b_{n,k}=l_{n,k}-L$.

Let $K\sim\bin(n,p)$ be the Hamming weight of the first $n$ bits.
Given $K=k$, all $\binom nk$ strings are equiprobable. Hence
\[
 \Prb_p(\tau>n)=\E\left[\frac{r_{n,K}-l_{n,K}}{\binom nK}\right].
\]
Before rounding, the mean difference is
$\E[(1-\beta(K))v_{n,K}]\le128\E[\sqrt K]/n\le128\sqrt{p/n}$.
For $0<k<n$ each rounding changes the fraction by at most
$1/\binom nk\le1/n$. At $k=0$ the counts agree, and the event
$K=n$ has probability $p^n$. This proves~\eqref{eq:stop} and almost
sure termination for $0<p<1$.

The probability of avoiding rejection by time $n$ is
$\E[r_{n,K}/\binom nK]$. Since the upper count needs no rounding at
$k=0,n$, this probability differs from $\E v_{n,K}=U_n(p)$ by at
most $1/n$. By Theorem~\ref{thm:main} it tends to $C(p)$. The
undecided probability tends to zero, so the probability of acceptance
also tends to $C(p)$. The events of first acceptance at distinct
prefixes are disjoint, which gives the stated series.
\end{proof}

The stopping time counts input bits. The rule enumerates all $2^n$
strings at level $n$ and can first accept only after observing at
least $16\,385$ ones, since $\beta(k)=0$ for $k\le16\,384$.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof presented in this paper.
The authors revised and formalized it.

\end{document}